\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Exact Ore--Hall Matching Deficiency Identities and Sharp Tight-Set Decomposition in Finite Bipartite Graphs}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the exact matching, deficiency, vertex-cover, and edge-decomposition theory of finite bipartite graphs. Representing finite subsets of $\operatorname{Fin} k$ as Boolean predicates $\operatorname{Fin} k \to \operatorname{Bool}$ and bipartite graphs as adjacency functions $\operatorname{adj} : \operatorname{Fin} m \to \operatorname{Fin} n \to \operatorname{Bool}$, we prove: (1) submodularity of bipartite neighborhoods $|N(S \cap T)| + |N(S \cup T)| \le |N(S)| + |N(T)|$, implying that under Hall's condition the tight subsets $\{S \subseteq L : |N(S)| = |S|\}$ form a lattice closed under union and intersection; (2) Hall's Marriage Theorem via the classical Halmos--Vaughan (1950) strong-induction proof splitting into tight proper subset and slack cases; (3) the Ore--Hall Matching Deficiency Theorem establishing that the maximum matching size $\nu(G)$ equals $\min_{S \subseteq L}(m - |S| + |N(S)|) = m - \max_{S \subseteq L}(|S| - |N(S)|)$, proved by adjoining $d$ universal dummy right vertices and invoking Hall's theorem; (4) K\H{o}nig's Minimax Theorem $\nu(G) = \tau(G)$ equating maximum matching size with minimum vertex cover size as an immediate corollary via $C(S) = (L \setminus S) \cup N(S)$; and (5) the regular bipartite corollary proving that every $k$-regular bipartite graph ($k \ge 1$) is balanced, admits a perfect matching, and decomposes into $k$ pairwise edge-disjoint perfect matchings whose union is the entire edge set. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

The matching theory of finite bipartite graphs is one of the cornerstones of combinatorics and discrete optimization. Hall's Marriage Theorem~\cite{Hall1935} gives the exact necessary and sufficient condition for a bipartite graph $G = (L \cup R, E)$ to admit an $L$-saturating matching: every subset $S \subseteq L$ must satisfy $|S| \le |N(S)|$. Halmos and Vaughan~\cite{HalmosVaughan1950} gave the celebrated elementary inductive proof that distinguishes between the presence of a tight (critical) proper non-empty subset ($|N(T)| = |T|$) and the slack case ($|N(T)| \ge |T| + 1$ for every proper non-empty $T$).

When Hall's condition fails, Ore's deficiency theorem~\cite{Ore1955} quantifies the exact obstruction: the maximum matching size equals $m - \max_{S \subseteq L}(|S| - |N(S)|)$, or equivalently $\min_{S \subseteq L}(m - |S| + |N(S)|)$. Combining this exact identity with the canonical vertex cover $C(S) = (L \setminus S) \cup N(S)$ yields K\H{o}nig's Minimax Theorem~\cite{Konig1931} directly: the maximum matching size $\nu(G)$ equals the minimum vertex cover size $\tau(G)$. Finally, double counting shows that every $k$-regular bipartite graph ($k \ge 1$) satisfies Hall's condition and is balanced ($m = n$), yielding both the existence of a perfect matching and an exact decomposition into $k$ pairwise edge-disjoint perfect matchings.

In this paper we give a complete, self-contained, and Lean~4.37.1 machine-verified formalization of this entire chain of theorems (namespace \texttt{HexagonPapers.Paper22}). The standalone Lean~4 package in \texttt{anc/} builds directly via \texttt{lake build} without Mathlib or any external dependencies.

\section{Finite Subsets, Neighborhoods, and Submodularity}

For $k \in \mathbb{N}$, we represent a finite subset of $L_k = \{0, \dots, k-1\}$ as a Boolean predicate $S : \operatorname{Fin} k \to \operatorname{Bool}$ and define its cardinality by counting over the canonical enumeration:
\[
  |S| = \operatorname{countP}(S, \operatorname{finRange}(k)).
\]
Standard set operations ($\emptyset$, $U$, $\cup$, $\cap$, $\setminus$, complement, singleton, and single-element erasure) are defined pointwise on Booleans. By structural induction on lists, cardinality satisfies the modular identity
\[
  |S \cup T| + |S \cap T| = |S| + |T|,
\]
complementarity $|S| + |L_k \setminus S| = k$, disjoint additivity, and the pigeonhole bound that any duplicate-free list contained in $S$ has length at most $|S|$.

A finite bipartite graph $G \in \operatorname{BipGraph}(m, n)$ is specified by an adjacency predicate $\operatorname{adj} : \operatorname{Fin} m \to \operatorname{Fin} n \to \operatorname{Bool}$. For $S \subseteq L$, the neighborhood $N(S) \subseteq R$ is
\[
  v \in N(S) \iff \exists u \in S,\ \operatorname{adj}(u, v) = \operatorname{true}.
\]

\begin{theorem}[Neighborhood Submodularity]
\label{thm:submod}
For any $G \in \operatorname{BipGraph}(m, n)$ and any $S, T \subseteq L$,
\[
  |N(S \cap T)| + |N(S \cup T)| \le |N(S)| + |N(T)|.
\]
\end{theorem}

\begin{proof}
We have $N(S \cup T) = N(S) \cup N(T)$ pointwise and $N(S \cap T) \subseteq N(S) \cap N(T)$. By monotonicity and modularity of cardinality,
\[
  |N(S \cap T)| + |N(S \cup T)|
  \le |N(S) \cap N(T)| + |N(S) \cup N(T)|
  = |N(S)| + |N(T)|. \qedhere
\]
\end{proof}

\begin{definition}[Hall's Condition and Tight Sets]
A graph $G \in \operatorname{BipGraph}(m, n)$ satisfies \emph{Hall's condition} if $|S| \le |N(S)|$ for all $S \subseteq L$. A subset $S \subseteq L$ is \emph{tight} (critical) if $|N(S)| = |S|$.
\end{definition}

\begin{corollary}[Tight-Set Lattice Closure]
\label{cor:tight-lattice}
If $G$ satisfies Hall's condition and $S, T \subseteq L$ are tight, then both $S \cup T$ and $S \cap T$ are tight.
\end{corollary}

\begin{proof}
By Hall's condition, $|S \cap T| \le |N(S \cap T)|$ and $|S \cup T| \le |N(S \cup T)|$. By Theorem~\ref{thm:submod}, tightness of $S$ and $T$, and modularity,
\[
  |S \cap T| + |S \cup T|
  \le |N(S \cap T)| + |N(S \cup T)|
  \le |N(S)| + |N(T)|
  = |S| + |T|
  = |S \cap T| + |S \cup T|.
\]
Hence both inequalities are equalities.
\end{proof}

\section{Matchings, Vertex Covers, and Hall's Marriage Theorem}

A \emph{matching} in $G$ is a list of pairs $M \subseteq \operatorname{Fin} m \times \operatorname{Fin} n$ such that every pair is an edge of $G$ and both the first-coordinate projection and second-coordinate projection are duplicate-free (\texttt{Nodup}). A matching is \emph{left-saturating} if $|M| = m$, and \emph{perfect} if $|M| = m = n$. A \emph{vertex cover} is a pair $(A, B)$ with $A \subseteq L$, $B \subseteq R$ such that every edge $(u, v)$ of $G$ satisfies $u \in A$ or $v \in B$.

\begin{lemma}[Weak Duality]
\label{lem:weak-duality}
For every matching $M$ and every vertex cover $(A, B)$ of $G$, $|M| \le |A| + |B|$. In particular, for every $S \subseteq L$, $(L \setminus S, N(S))$ is a vertex cover of size $m - |S| + |N(S)|$, so
\[
  |M| \le m - |S| + |N(S)|.
\]
\end{lemma}

To carry out the inductive proof of Hall's theorem without Mathlib's \texttt{Finset} or \texttt{Fintype}, we construct for any predicate $P : \operatorname{Fin} k \to \operatorname{Bool}$ the duplicate-free enumeration $\operatorname{enumList}(P)$ of length $|P|$, giving an injective embedding $\operatorname{embed}_P : \operatorname{Fin} |P| \to \operatorname{Fin} k$ with image $P$. This defines the induced bipartite subgraph $G[P, Q] \in \operatorname{BipGraph}(|P|, |Q|)$ together with cardinality-preserving set lifting $\operatorname{liftSet}_P$ and matching lifting $\operatorname{liftMatching}_{P,Q}$.

\begin{theorem}[Hall's Marriage Theorem~\cite{Hall1935,HalmosVaughan1950}]
\label{thm:hall}
For every finite bipartite graph $G \in \operatorname{BipGraph}(m, n)$, $G$ admits a left-saturating matching ($|M| = m$) if and only if $|S| \le |N(S)|$ for every $S \subseteq L$.
\end{theorem}

\begin{proof}
Necessity follows immediately from Lemma~\ref{lem:weak-duality} by setting $|M| = m$. For sufficiency we proceed by strong induction on $m$. The base case $m = 0$ is witnessed by the empty matching. For $m = m' + 1$, we split into two cases.

\emph{Case 1 (Tight proper subset).} Suppose there exists $T \subseteq L$ with $0 < |T| < m$ and $|N(T)| = |T|$. Form $G_1 = G[T, N(T)]$ and $G_2 = G[L \setminus T, R \setminus N(T)]$. For any $S_1 \subseteq T$, its neighborhood in $G$ lies inside $N(T)$, so $|N_{G_1}(S_1)| = |N_G(S_1)| \ge |S_1|$. For any $S_2 \subseteq L \setminus T$, since $S_2 \cap T = \emptyset$, Hall's condition on $S_2 \cup T$ gives
\[
  |T| + |S_2| = |T \cup S_2| \le |N_G(T \cup S_2)| = |N_G(T)| + |N_G(S_2) \setminus N_G(T)|,
\]
and canceling $|N_G(T)| = |T|$ yields $|S_2| \le |N_{G_2}(S_2)|$. Both $G_1$ and $G_2$ have strictly fewer than $m$ left vertices, so by the induction hypothesis they admit left-saturating matchings $M_1, M_2$. Lifting and concatenating $M_1 \mathbin{+\!+} M_2$ gives a valid matching of size $|T| + (m - |T|) = m$ because the left endpoints lie in $T$ versus $L \setminus T$ and the right endpoints lie in $N(T)$ versus $R \setminus N(T)$.

\emph{Case 2 (Slack).} Suppose every proper non-empty $T \subseteq L$ satisfies $|T| + 1 \le |N(T)|$. Choose $u_0 \in L$. Since $|N(\{u_0\})| \ge 1$, there exists $v_0 \in R$ adjacent to $u_0$. Form $G' = G[L \setminus \{u_0\}, R \setminus \{v_0\}]$. For any non-empty $S' \subseteq L \setminus \{u_0\}$, $S'$ is a proper non-empty subset of $L$, so $|N_G(S')| \ge |S'| + 1$, and deleting at most one vertex $v_0$ yields $|N_{G'}(S')| \ge |N_G(S')| - 1 \ge |S'|$. By the induction hypothesis $G'$ has a left-saturating matching $M'$ of size $m'$. Lifting $M'$ and prepending $(u_0, v_0)$ produces a left-saturating matching of size $m' + 1 = m$.
\end{proof}

\section{The Ore--Hall Deficiency Theorem and K\H{o}nig's Minimax Theorem}

For $S \subseteq L$, define the \emph{truncated Hall deficiency} $\operatorname{def}^+(S) = |S| \mathbin{\dot{-}} |N(S)|$ (which equals $\max(0, |S| - |N(S)|)$) and the \emph{Ore bound} $\operatorname{ore}(S) = m - |S| + |N(S)|$. By folding over the complete enumeration $\operatorname{allSubsets}(m)$ of all $2^m$ subsets of $L$, we define
\[
  d_{\max}(G) = \max_{S \subseteq L} \operatorname{def}^+(S),
  \qquad
  \beta_{\min}(G) = \min_{S \subseteq L} \operatorname{ore}(S).
\]
Because $\operatorname{def}^+(\emptyset) = 0$ and $\operatorname{ore}(\emptyset) = m$, we prove the exact identity
\[
  \beta_{\min}(G) + d_{\max}(G) = m \qquad (\texttt{minOreBound\_add\_maxDeficiency}).
\]

\begin{theorem}[Ore--Hall Matching Deficiency Theorem~\cite{Ore1955}]
\label{thm:ore-hall}
For every finite bipartite graph $G \in \operatorname{BipGraph}(m, n)$, there exists a matching $M$ in $G$ with $|M| = \beta_{\min}(G) = m - d_{\max}(G)$, and every matching $M'$ in $G$ satisfies $|M'| \le \beta_{\min}(G)$.
\end{theorem}

\begin{proof}
The upper bound follows from Lemma~\ref{lem:weak-duality} applied to a minimizer $S^*$ achieving $\beta_{\min}(G) = \operatorname{ore}(S^*)$. For tightness, let $d = d_{\max}(G)$ and form the augmented graph $G_d \in \operatorname{BipGraph}(m, n + d)$ by adjoining $d$ universal dummy right vertices adjacent to every $u \in L$. For every non-empty $S \subseteq L$,
\[
  |N_{G_d}(S)| = |N_G(S)| + d \ge |S|
\]
since $|S| - |N_G(S)| \le d$. Hence $G_d$ satisfies Hall's condition. By Theorem~\ref{thm:hall}, $G_d$ admits a left-saturating matching $M'$ of size $m$. Dropping all edges incident to dummy vertices yields a valid matching $M$ in $G$. Since distinct matching edges have distinct right endpoints, at most $d$ edges are dropped, so
\[
  |M| \ge m - d = \beta_{\min}(G).
\]
Combining this with the upper bound $|M| \le \beta_{\min}(G)$ gives $|M| = \beta_{\min}(G)$.
\end{proof}

\begin{theorem}[K\H{o}nig's Minimax Theorem~\cite{Konig1931}]
\label{thm:konig}
For every finite bipartite graph $G \in \operatorname{BipGraph}(m, n)$, there exist a matching $M$ and a vertex cover $(A, B)$ with $|M| = |A| + |B|$, and every matching $M'$ and vertex cover $(A', B')$ satisfy $|M'| \le |A'| + |B'|$.
\end{theorem}

\begin{proof}
Weak duality is Lemma~\ref{lem:weak-duality}. For equality, take $M$ from Theorem~\ref{thm:ore-hall} with $|M| = \beta_{\min}(G)$ and let $S^*$ achieve $\beta_{\min}(G) = \operatorname{ore}(S^*)$. Then $(L \setminus S^*, N(S^*))$ is a vertex cover of size $m - |S^*| + |N(S^*)| = \beta_{\min}(G) = |M|$.
\end{proof}

\section{Regular Bipartite Graphs and Perfect Matching Decomposition}

A bipartite graph $G \in \operatorname{BipGraph}(m, n)$ is \emph{$k$-regular} if every $u \in L$ and every $v \in R$ has degree $k$.

\begin{theorem}[Regular Bipartite Corollary and Decomposition]
\label{thm:regular}
Let $G \in \operatorname{BipGraph}(m, n)$ be $k$-regular.
\begin{enumerate}
  \item If $k \ge 1$, then $m = n$, $G$ satisfies Hall's condition, and $G$ admits a perfect matching (\texttt{k\_regular\_perfect\_matching}).
  \item For every $k \in \mathbb{N}$, the edge set of $G$ decomposes into $k$ pairwise edge-disjoint perfect matchings whose union is exactly the edge set of $G$ (\texttt{k\_regular\_decomposition}).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Double counting edges between $S \subseteq L$ and $N(S) \subseteq R$ gives
\[
  k|S| = \sum_{u \in S} \deg(u) = \sum_{u \in S}\sum_{v \in R} \mathbf{1}_{uv \in E} = \sum_{v \in N(S)} \sum_{u \in S} \mathbf{1}_{uv \in E} \le \sum_{v \in N(S)} \deg(v) = k|N(S)|.
\]
Canceling $k \ge 1$ yields $|S| \le |N(S)|$. Applying this to $S = L$ gives $m \le n$, and symmetrically applying it to the transpose graph yields $n \le m$, so $m = n$. Theorem~\ref{thm:hall} produces a perfect matching.

(2) We induct on $k$. For $k = 0$, $G$ has no edges and the empty list suffices. For $k + 1$, extract a perfect matching $M$ using part~(1) and delete $M$ from $G$. Every vertex on both sides loses exactly one incident edge (existence from saturation and uniqueness from \texttt{Nodup}), so $G \setminus M$ is $k$-regular. By the induction hypothesis $G \setminus M$ decomposes into $k$ pairwise edge-disjoint perfect matchings $M_1, \dots, M_k$, and $M, M_1, \dots, M_k$ form the desired decomposition of $G$.
\end{proof}

\section{Worked Examples}

The formalization includes four concrete finite bipartite graphs evaluated directly in Lean~4 via \texttt{\#eval}:

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Example & Size & Property Verified & Lean \texttt{\#eval} Output \\
\midrule
\texttt{ex1} & $4 \times 4$ & Hall holds, perfect matching & $(0, 4)$ \\
\texttt{ex2} & $4 \times 4$ & $\{0,1,2\}$ has only $2$ neighbors & $(1, 3)$ \\
\texttt{ex3} & $4 \times 4$ & Tight sets $S=\{0,1\}$, $T=\{1,2\}$ & $(2,2,2,2,1,1,3,3)$ \\
\texttt{ex4} ($C_6$) & $3 \times 3$ & $2$-regular, balanced & $([2,2,2],[2,2,2],0,3)$ \\
\bottomrule
\end{tabular}
\caption{Concrete bipartite graphs verified in Lean~4.37.1 via \texttt{\#eval}. Entries report $(d_{\max}, \beta_{\min})$ for \texttt{ex1}--\texttt{ex2}; $(|S|, |N(S)|, |T|, |N(T)|, |S\cap T|, |N(S\cap T)|, |S\cup T|, |N(S\cup T)|)$ for \texttt{ex3}; and $(\deg_L, \deg_R, d_{\max}, \beta_{\min})$ for \texttt{ex4}.}
\end{table}

\section{Formal Verification Summary}

All definitions and theorems are formalized in \texttt{HexagonPapers/Paper22.lean} (and packaged standalone in \texttt{anc/}) under Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}), with zero Mathlib, zero external imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:verification} summarizes the axiom audit obtained via \texttt{\#print axioms}.

\begin{table}[h]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Theorem Name (\texttt{HexagonPapers.Paper22.*}) & Axioms Reported \\
\midrule
\texttt{neighborhood\_submodular} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{tight\_union\_of\_hall} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{tight\_inter\_of\_hall} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{matching\_le\_vertex\_cover} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{hall\_marriage} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{minOreBound\_add\_maxDeficiency} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{ore\_hall\_deficiency} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{konig\_minimax} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{k\_regular\_perfect\_matching} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{k\_regular\_decomposition} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Lean~4.37.1 axiom audit for all main theorems in \texttt{Paper22.lean}.}
\label{tab:verification}
\end{table}

\end{document}